\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={What two round spheres share: the free field of flat four-space gives half a thermal partition function, whose three terms are Stefan--Boltzmann, the entropy of one sphere and the Casimir energy},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{What two round spheres share: the free field of flat four-space
gives half a thermal partition function, whose three terms are
Stefan--Boltzmann, the entropy of one sphere and the Casimir energy}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
Take the Euclidean free massless scalar on \(\mathbb R^4\) and two
nested round three-spheres --- geometrically a nested pair in
\(\mathbb R^4\), and physically two positions of one advancing
hypersurface (leaf) in its history. We compute the mutual information
between the field's values at the two positions. It depends only on
their inversive distance \(\tau\), with
\(\cosh\tau = (a^2 + b^2 - d^2)/2ab\): the canonical correlations are
\(e^{-n\tau}\) with multiplicity \(n^2\), and
\[I(\tau) = -\tfrac12\sum_{n\ge1}n^2\ln\big(1 - e^{-2n\tau}\big).\]
Concentric placement shares the least. This is exactly half the
logarithm of the thermal partition function of the conformally coupled
scalar on \(S^1_\beta\times S^3\) at \(\beta = 2\tau\), less its Casimir
term. Two positions of the leaf in flat space, with no time and no heat
bath, therefore carry a thermal partition function. Its small-\(\tau\)
expansion stops after three terms,
\(\pi^4/720\tau^3 - \zeta(3)/8\pi^2 + \tau/240\), plus a remainder of
order \(\tau^{-2}e^{-2\pi^2/\tau}\), which we give in closed form. The
three terms are the Stefan--Boltzmann term; the zeta-regularised entropy
of the field on a single sphere, \(\tfrac12\zeta'(-2)\), which is
independent of normalisation; and the Casimir energy
\(\tfrac12\zeta(-3)\). Equivalently, \(I(u) - u/240\) is the sum of
one-sphere free energies over the harmonics \(\nu_k = \pi k/u\) of the
doubled gap, with the Stefan--Boltzmann term as the summed volume rung
and each divisor coefficient \(\sigma_3(m)\) in the remainder collecting
harmonic \(k\) times great-circle winding \(w\) with \(kw = m\) at
weight \(k^3\). The slope is an Eisenstein series,
\(I' = (1 - E_4)/240\). Its weight-four transformation pairs near and
far separations, \(\tau \leftrightarrow \pi^2/\tau\), and integrated
twice it is Ramanujan's formula for \(\zeta(3)\).
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322823}{10.5281/zenodo.24322823},
with its verification scripts (tests 607 and 660) and run log. Appendix
V indexes every displayed result against the check that verifies it and
discloses the use of AI systems. The author's other work is archived at
concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} The conformal map
\(\mathbb R^4\setminus\{0\} \to \mathbb R\times S^3\),
\(x \mapsto (\ln|x|, x/|x|)\), is radial quantisation: concentric
spheres become slices of a cylinder. The thermal partition function of a
free conformal field on \(S^1_\beta\times S^{d-1}\), its Casimir energy
and its behaviour under \(\beta \to 4\pi^2/\beta\) were studied by Cardy
(1991). The modular properties of free fields in \(d > 2\) have been
revisited recently (Lei and van Leuven 2024). For the scalar in four
dimensions they reduce to the weight-four Eisenstein series, and
Ramanujan's formula for \(\zeta(3)\) (Berndt 1989, Entry 21(i)) is the
Eichler integral of the same transformation. Separately, the mutual
information of two spheres is studied in quantum field theory as
entanglement information between spacelike regions (Shiba 2012; Cardy
2013). That is a different object: a quantum quantity in a Lorentzian
theory, with ultraviolet subtleties at contact.

\textbf{What is new.} The object is the Gaussian mutual information
between the values of the Euclidean free field on two nested round
spheres in flat \(\mathbb R^4\). The results are:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the information depends only on the inversive distance \(\tau\), with
  canonical correlations \(e^{-n\tau}\), and is least for concentric
  spheres (Propositions 2.1--2.3, checked directly for a non-concentric
  pair);
\item
  it equals half the thermal log partition function of the conformal
  field on \(S^3\) at \(\beta = 2\tau\), without its Casimir term
  (Proposition 3.1): two positions in flat space carry a thermal
  partition function;
\item
  its three power terms are Stefan--Boltzmann, the zeta-regularised
  entropy of the field on \textbf{one} sphere and the Casimir energy
  (Proposition 4.2): the constant in what two positions share is the
  constant in one sphere's entropy;
\item
  the full shared information is a sum of one-sphere free energies over
  the harmonics of the doubled gap, with the remainder's divisor
  function \(\sigma_3(m)\) arising as harmonic times great-circle
  winding (Proposition 4.3);
\item
  the near--far duality and the remainder in closed form (Proposition
  5.1).
\end{enumerate}

Items 3--5 use standard transformations, and they land on the
information between two nested spheres in flat space: a thermal
partition function with no time and no heat bath.

In the physical base there is one leaf and the stack is its history: the
two nested spheres are two positions of that one advancing hypersurface
in flat four-space {[}W4{]}, and the field is its measure {[}W1{]}.

\textbf{Plan.} Section 2 computes the information. Section 3 identifies
the partition function. Section 4 gives the three-term expansion, its
terms, and the sum over the gap's harmonics; Section 5 gives the
duality. Section 6 states the scope.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-two-spheres-share}{%
\subsection{2. What two spheres share}\label{what-two-spheres-share}}

The free massless scalar \(\xi\) on \(\mathbb R^4\) has covariance
\(K(x, y) = 1/4\pi^2|x - y|^2\). Let \(S_a = \{|x| = a\}\) and
\(S_b = \{|x - d\,e_1| = b\}\) be nested, \(0 < a < b\) and
\(0 \le d < b - a\), with inversive distance
\[\cosh\tau = \frac{a^2 + b^2 - d^2}{2ab}. \tag{2.1}\] The mutual
information \(I(S_a; S_b)\) is that of the Gaussian fields
\(\xi|_{S_a}\) and \(\xi|_{S_b}\) (physically, two positions of the one
advancing leaf in its history). It is the sum over canonical
correlations \(c_j\) of \(-\tfrac12\ln(1 - c_j^2)\), the value for a
Gaussian pair \emph{(test 607 P2)}. It is finite: the correlations below
are \(e^{-n\tau}\) with multiplicity \(n^2\), and
\(\sum_nn^2e^{-2n\tau} < \infty\) for \(\tau > 0\), so the
cross-correlation operator is Hilbert--Schmidt (Gel'fand and Yaglom
1959).

\textbf{Proposition 2.1 (concentric spheres).} \emph{For \(d = 0\), on
harmonics of degree \(\ell\) (multiplicity \(n^2\), \(n = \ell + 1\)),
the correlation between the field's components on the two spheres is
\((a/b)^n\). With \(\tau = \ln(b/a)\),}
\[I(\tau) = -\tfrac12\sum_{n\ge1}n^2\ln\big(1 - e^{-2n\tau}\big). \tag{2.2}\]

\emph{Proof.} By rotation invariance the cross- and auto-covariances are
diagonal in the harmonics. By Funk--Hecke their degree-\(\ell\)
eigenvalues are
\(\lambda_\ell(a, b) = a^\ell/(2(\ell + 1)b^{\ell + 2})\) and
\(\lambda_\ell(r, r) = 1/(2(\ell + 1)r^2)\), from the expansion of
\(|ax - by|^{-2}\) in Chebyshev polynomials \(U_\ell\), as operators
against the unit sphere's volume \(d\nu\); the correlations do not
depend on that normalisation. The correlation is
\(\lambda_\ell(a, b)/\sqrt{\lambda_\ell(a, a)\lambda_\ell(b, b)} = (a/b)^{\ell + 1}\).
\(\square\) \emph{(test 607 P1, \(\ell \le 6\), to \(10^{-30}\))}

\textbf{Proposition 2.2 (any nested pair).} \emph{For nested spheres in
general position the canonical correlations are \(e^{-n\tau}\), with
multiplicity \(n^2\), and \(I = I(\tau)\) with \(\tau\) from (2.1).}

\emph{Proof.} An inversion \(\varphi\) about a limit point of the pencil
of the two spheres sends them to a concentric pair of radius ratio
\(e^\tau\). The inversive distance is a Möbius invariant. The field is
conformally invariant with weight one:
\(|\varphi(x) - \varphi(y)|^2 = \Omega(x)\Omega(y)|x - y|^2\), so
\(\Omega\,\xi\circ\varphi\) has the law of \(\xi\). Mutual information
is unchanged by invertible maps applied to each side. \(\square\)
\emph{(test 607 P3: (a) the identity for an inversion; (b) the
concentric image of \((a, b, d) = (1, 2.2, 0.6)\), ratio \(e^\tau\) to
\(10^{-12}\); (c) the canonical correlations of the zonal components,
computed directly from the cross-covariance of the non-concentric pair,
\(0.5030550406, 0.2530643739, \ldots = e^{-n\tau}\),
\(n = 1, \ldots, 5\), to \(10^{-14}\))}

\textbf{Corollary 2.3 (concentric placement shares least).} \emph{At
fixed radii, \(\tau\) is largest at \(d = 0\), so concentric positions
of the leaf share the least information.} \emph{(P3(d))}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{half-a-partition-function}{%
\subsection{3. Half a partition
function}\label{half-a-partition-function}}

Let \(Z(\beta)\) be the partition function of the conformally coupled
scalar on \(S^1_\beta\times S^3\), with \(S^3\) of unit radius. Its
single-particle energies are \(n = 1, 2, \ldots\) with degeneracy
\(n^2\), and its Casimir energy is
\(E_0 = \tfrac12\sum n^3 = \tfrac12\zeta(-3) = \tfrac1{240}\). So
\[\ln Z(\beta) = -\beta E_0 - \sum_{n\ge1}n^2\ln\big(1 - e^{-\beta n}\big).\]

\textbf{Proposition 3.1.} \emph{For two nested positions at inversive
distance \(\tau\),}
\[I(\tau) = \tfrac12\ln Z(2\tau) + \frac{\tau}{240}. \tag{3.1}\]

\emph{Proof.} Compare (2.2) with \(\ln Z\) at \(\beta = 2\tau\).
\(\square\) \emph{(test 607 P6)}

So the information two positions of the leaf share is half the thermal
free energy, with the sign of \(\ln Z\), of the conformal field on one
sphere, at the temperature \(1/2\tau\) set by their separation. In
radial quantisation the shell between concentric positions of radii
\(a\) and \(ae^\tau\) is the cylinder \([0, \tau]\times S^3\), and
\(2\tau\) is that length out and back. Each mode \(n\) of the field on
the cylinder is a stationary Gaussian process in the radial variable
with correlation \(e^{-n|t - t'|}\). Its information across separation
\(\tau\), \(-\tfrac12\ln(1 - e^{-2n\tau})\), is half the free energy of
an oscillator of frequency \(n\) at \(\beta = 2\tau\). No time and no
heat bath enter. The thermal form is a property of two positions of the
leaf in flat space.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{three-terms-and-the-gaps-harmonics}{%
\subsection{4. Three terms and the gap's
harmonics}\label{three-terms-and-the-gaps-harmonics}}

\textbf{Proposition 4.1 (the expansion stops).} \emph{The Mellin
transform of \(I\) is}
\[\int_0^\infty I(u)\,u^{s-1}\,du = \tfrac12\Gamma(s)\,2^{-s}\,\zeta(s + 1)\,\zeta(s - 2), \tag{4.1}\]
\emph{and}
\[I(u) = \frac{\pi^4}{720\,u^3} - \frac{\zeta(3)}{8\pi^2} + \frac{u}{240} + R(u), \qquad
R(u) = -\sum_{m\ge1}\sigma_3(m)\Big(\frac{\pi^2}{2m\,u^2} + \frac1{2m^2u} + \frac1{4m^3\pi^2}\Big)e^{-2m\pi^2/u}, \tag{4.2}\]
\emph{with \(\sigma_3(m) = \sum_{d\mid m}d^3\) the divisor function.}

\emph{Proof.} Expanding the logarithm,
\(I(u) = \tfrac12\sum_{n,k}n^2k^{-1}e^{-2nku}\), and term-by-term
integration gives (4.1). The poles at \(s = 3, 0, -1\) give the three
terms. At \(s = 0\) both \(\Gamma(s)\) and \(\zeta(s + 1)\) have poles,
which would give a \(\ln u\) term, but the trivial zero
\(\zeta(-2) = 0\) leaves a simple pole with residue
\(\tfrac12\zeta'(-2) = -\zeta(3)/8\pi^2\): the same zero that makes the
one-sphere entropy scale-free in Proposition 4.2(b). At
\(s = -2, -3, \ldots\) one of \(\zeta(s - 2)\), \(\zeta(s + 1)\) is at a
trivial zero, so every further residue vanishes. \(R\) is derived in
Section 5. \(\square\) \emph{(test 607 P4: (4.1) at \(s = 5\) and \(8\)
to \(10^{-30}\); (4.2) at \(u = 0.1, 0.5, 1.3, 2.5\) to \(10^{-60}\))}

\textbf{Proposition 4.2 (what the three terms are).}

\emph{(a) \(\pi^4/720u^3\) is the Stefan--Boltzmann term of
\(\tfrac12\ln Z(\beta)\), \(\tfrac12\cdot\pi^4/45\beta^3\) at
\(\beta = 2u\).}

\emph{(b) \(-\zeta(3)/8\pi^2 = \tfrac12\zeta'(-2)\) is the
zeta-regularised Gaussian entropy of the field on one sphere. The
field's trace on a sphere has precision \(c\,B\) with
\(B = \sqrt{-\Delta + 1}\) and \(c > 0\) a normalisation, and
\(-\tfrac12\ln\det_\zeta(cB) = \tfrac12\zeta'(-2)\) for every \(c\),
because \(\zeta_{cB}(s) = c^{-s}\zeta(s - 2)\) and \(\zeta(-2) = 0\).
The constant term of what two positions share is the entropy of one, and
it carries no scale.}

\emph{(c) \(u/240\) is the Casimir term. By (3.1) it is exactly what
\(\ln Z\) subtracts: \(\tfrac12\ln Z(2u)\) has no linear term, as the
factor \(q^{1/24}\) completes Dedekind's \(\eta\).} \emph{(test 607 P5,
P6)}

\textbf{Proposition 4.3 (the gap's harmonics and \(\sigma_3\) as
harmonic times winding).} \emph{Let \(F(\nu)\) be the zeta-regularised
free energy of a massive scalar of mass \(\nu\) on the unit three-sphere
(operator \(-\Delta + 1 + \nu^2\), eigenvalues \(n^2 + \nu^2\) with
degeneracy \(n^2\)), and let
\(R_1(\nu) = F(\nu) + \tfrac\pi6\nu^3 = \pi\int_\nu^\infty\frac{t^2\,dt}{e^{2\pi t} - 1}\)
be its non-volume part. Then:}
\[I(u) - \frac{u}{240} = -\tfrac12 F(0) + \frac{\pi^4}{720\,u^3} - \sum_{k\ge1}R_1\!\left(\frac{\pi k}{u}\right). \tag{4.3}\]

\begin{itemize}
\tightlist
\item
  \emph{The \(k = 0\) harmonic is the stage operator,
  \(-\tfrac12 F(0) = -\zeta(3)/8\pi^2\); each \(k \ge 1\) is the leaf
  with mass \(\nu_k = \pi k/u\), the \(k\)-th harmonic of the doubled
  gap \(2u\).}
\item
  \emph{The Stefan--Boltzmann term is the volume rung summed over the
  harmonics: \((\pi^4/6u^3)\zeta(-3) = \pi^4/720u^3\).}
\item
  \emph{Expanding \((e^{2\pi t} - 1)^{-1} = \sum_{w\ge1}e^{-2\pi w t}\)
  writes \(R_1(\nu_k)\) as a sum over great-circle windings \(w \ge 1\);
  the \texttt{(harmonic\ k,\ winding\ w)} term is exactly
  \(k^3 g(kw, u)e^{-2\pi^2 kw/u}\) with
  \(g(m, u) = \frac{\pi^2}{2mu^2} + \frac{1}{2m^2u} + \frac{1}{4\pi^2 m^3}\).
  Collecting all pairs with \(kw = m\) at weight \(k^3\) produces the
  divisor function \(\sigma_3(m) = \sum_{k\mid m}k^3\) in (4.2).}
\item
  \emph{Along three ordered positions \(A < B < C\) of the leaf, the
  per-mode correlations multiply, \(r_{13} = r_{12}r_{23}\), so
  \(I(A; C \mid B) = 0\) (the history is Markovian), and the middle
  position's conditional law given the outer two is a forward factor
  times a backward factor with variance
  \(2\sinh(nd_1)\sinh(nd_2)/\sinh(n(d_1 + d_2))\).} \emph{(test 660
  P1--P7)}
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{near-and-far-separations}{%
\subsection{5. Near and far
separations}\label{near-and-far-separations}}

\textbf{Proposition 5.1.} \emph{The slope of the shared information is
an Eisenstein series,}
\[I'(u) = -\sum_{n\ge1}\frac{n^3}{e^{2nu} - 1} = \frac{1 - E_4(iu/\pi)}{240}, \tag{5.1}\]
\emph{and \(E_4\)'s weight-four transformation gives, exactly,}
\[I'(u) - \frac1{240} = \Big(\frac\pi u\Big)^4\Big[I'\Big(\frac{\pi^2}u\Big) - \frac1{240}\Big]. \tag{5.2}\]
\emph{Integrated from \(u = 0\) this gives \(R\) in (4.2). Integrated
twice more, with \(S(a) = \sum_kk^{-3}/(e^{2ak} - 1)\) and
\(ab = \pi^2\), it is Ramanujan's formula}
\[\frac{\tfrac12\zeta(3) + S(a)}a + \frac{\tfrac12\zeta(3) + S(b)}b = \frac{a^2}{180} + \frac{\pi^2}{36} + \frac{b^2}{180}. \tag{5.3}\]
\emph{(test 607 P7: (5.1) at \(u = 0.7\); (5.2) at \(u = 0.7, 1.9\);
(5.3) at \(a = 1.1\); all to \(10^{-40}\))}

So separations at inversive distance \(u\) and \(\pi^2/u\) are paired,
and \(u = \pi\) is paired with itself. Near positions share the three
terms of Section 4. Beyond them, to leading order, they share minus what
positions at the paired distance share, scaled by \(\pi^2/u^2\): the
first part of \(R\) is \(-(\pi^2/u^2)\,I(\pi^2/u)\). At \(u = \pi\),
(5.3) is the classical
\(\zeta(3) = 7\pi^3/180 - 2\sum_kk^{-3}/(e^{2\pi k} - 1)\). The heat
trace of \(-\Delta + 1\) on \(S^3\), the four-dimensional conformal
coupling \(R/6\) carried onto the sphere (eigenvalues \(n^2\)), stops
after its Weyl term by Jacobi's theta inversion,
\(t \leftrightarrow \pi^2/t\), up to \(O(t^{-5/2}e^{-\pi^2/t})\), as
\(I(u)\) stops up to \(R(u) = O(u^{-2}e^{-2\pi^2/u})\). The shared
information stops by \(E_4\)'s, \(u \leftrightarrow \pi^2/u\). Both are
modular, at different weights.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{scope}{%
\subsection{6. Scope}\label{scope}}

The results hold for the full field, every \(n \ge 1\). If the modes
\(n = 1, 2\) are removed, Möbius invariance fails, because those are the
modes the Möbius maps mix in. The missing modes add
\(\tfrac12\ln(1 - e^{-2u}) + 2\ln(1 - e^{-4u})\), one logarithm per mode
at small \(u\), and the expansion no longer stops. The information is
that of the classical Euclidean field, which is reflection positive. It
is not the entanglement mutual information of spacelike regions, and no
claim is made about that quantity.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_607\_two\_spheres\_share.py} (Python 3,
numpy, mpmath), 7 groups, 11 checks, all pass. The bundle also holds
\texttt{test\_660\_the\_gap\_harmonics.py} (11 checks), which the table
cites, all passing. Each script's docstring registers its checks before
the run. The run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Gaussian-pair information & P2 \\
Proposition 2.1 & P1 (Funk--Hecke, \(\ell \le 6\)) \\
Proposition 2.2 (inversion identity; concentric image; canonical
correlations of a non-concentric pair) & P3 (a)--(c) \\
Corollary 2.3 & P3 (d) \\
(4.1), (4.2) & P4 \\
Proposition 4.2(b) & P5 \\
Proposition 3.1; Proposition 4.2(c) & P6 \\
Proposition 4.3 (gap harmonics, \(\sigma_3\) as harmonic \(\times\)
winding, Markov property) & \texttt{test\_660} P1--P7 (this paper's
bundle) \\
Proposition 5.1 & P7 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification script. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by the script here or is a cited result.
All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  B. C. Berndt, \emph{Ramanujan's Notebooks, Part II}, Springer, New
  York, 1989, Chapter 14, Entry 21(i).
\item
  J. L. Cardy, \emph{Operator content and modular properties of
  higher-dimensional conformal field theories}, Nucl. Phys. B 366 (1991)
  403--419, doi:10.1016/0550-3213(91)90024-R.
\item
  J. Cardy, \emph{Some results on mutual information of disjoint regions
  in higher dimensions}, J. Phys. A 46 (2013) 285402, arXiv:1304.7985.
\item
  I. M. Gel'fand and A. M. Yaglom, \emph{Calculation of the amount of
  information about a random function contained in another such
  function}, Amer. Math. Soc. Transl. (2) 12 (1959) 199--246.
\item
  Y. Lei and S. van Leuven, \emph{Modularity in \(d > 2\) free conformal
  field theory}, arXiv:2406.01567 (2024).
\item
  N. Shiba, \emph{Entanglement entropy of two spheres}, JHEP 07 (2012)
  100, arXiv:1201.4865.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}